\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage[margin=26mm,top=25mm,bottom=26mm,headheight=14pt,headsep=9pt]{geometry}
\usepackage{xcolor}
\definecolor{ink}{RGB}{22,57,85}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
  pdftitle={Linking number, signature and writhe of random two-component two-bridge links},
  pdfauthor={Mohan Kolli}]{hyperref}
\usepackage{orcidlink}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\E}{\mathbb E}
\newcommand{\Z}{\mathbb Z}
\newcommand{\W}{\mathcal W}
\newcommand{\Links}{\mathcal L}
\newcommand{\Var}{\operatorname{Var}}

\newcommand{\PWr}{\operatorname{PWr}}
\newcommand{\sect}[1]{\section[#1]{\color{ink}#1}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\Large\bfseries\color{ink} Linking number, signature and writhe\\[3pt]
of random two-component two-bridge links\par}
\vspace{11pt}
{\large Mohan Kolli\,\orcidlink{0009-0008-0270-2045}}\\[3pt]
{\small\href{mailto:mohan@atemporalmath.org}{\texttt{mohan@atemporalmath.org}}}\\[3pt]
{\small 25 December 2026}
\end{center}

\begin{abstract}
Choose a two-component two-bridge link with $c$ crossings uniformly at
random, and then a relative orientation of its components. We prove a joint
local limit theorem for its linking number, its signature and the signed
sum of self-crossings in a reduced alternating diagram. Divided by $\sqrt c$,
the signature is asymptotically standard normal, as was recently shown for
two-bridge knots. Here it splits as the average signature over orientations, of
variance asymptotic to $c/3$, minus the linking number, of variance asymptotic to
$2c/3$, and after scaling the two are asymptotically independent. The linking number vanishes with probability asymptotic to
$\sqrt{3/(4\pi c)}$. For the Cerf--Stasiak prediction of the writhe of an
ideal link, averaged over orientations, exact cancellation has probability
asymptotic to $1/\sqrt{22\pi c}$. The proof cuts a word in two Conway twists
at the returns of one strand end. This gives an explicit rational generating
function for the words, and from it the second moments. For a combinatorial model of the
links the limit theorems and the second moments are also proved in Lean.
\end{abstract}

\sect{Results}

Two-bridge links are determined by words in two twists, so one can ask for the
law of an invariant on the links with a given crossing number. For
two-bridge \emph{knots} there are many such results. Stoimenow \cite{sto} counted these knots by
genus and signature, and found the asymptotic averages of the genus and of the absolute
signature and the asymptotic number with signature zero. Later papers treat the genus
\cite{genus}, the average absolute signature \cite{clmr} and a central limit theorem for the
signature \cite{baker}. This note treats the two-component links. Their linking number is a new source of randomness, and
the signature depends on the orientation only through it.

Let $\Links_c$ be the set of unoriented two-component two-bridge links with
crossing number $c$, where a link and its mirror image count separately unless
they are isotopic. The set is empty for $c=3$ and nonempty for $c=2$
and all $c\ge4$. For an oriented link $L$ write $\lambda$ for the linking
number of its components and $\sigma$ for the signature, normalized to be
$-2$ on the right-handed trefoil. Reversing one component negates $\lambda$.
By a theorem of Murasugi \cite{murasugi} the sum
\[
   \xi=\sigma+\lambda
\]
does not change, so $\xi$ is the average of the two signatures. Finally let $M$
be the sum of the signs of the self-crossings in a reduced alternating diagram.
It does not depend on the orientation, nor on the diagram, since flypes
\cite{mt} preserve it. The writhe of the diagram is $M+2\lambda$.

\begin{theorem}\label{joint}
Choose $L\in\Links_c$ uniformly and then one of its two relative orientations
with equal probability. Then $M\equiv c$ and $\lambda\equiv\xi+1$ modulo $2$,
and as $c\to\infty$, uniformly over all integers $m,x,l$ with $m\equiv c$ and
$l\equiv x+1$ modulo $2$,
\[
 \Pr(M=m,\ \xi=x,\ \lambda=l)=\frac{6\sqrt3}{(2\pi c)^{3/2}}
 \exp\!\left(-\frac{6x^2+3l^2+3(m+x)^2}{4c}\right)+o(c^{-3/2}).
\]
Thus $\xi$, $\lambda$ and $M+\xi$, divided by $\sqrt c$, converge jointly to
independent centred normal variables with variances $1/3$, $2/3$ and $2/3$.
\end{theorem}

\begin{corollary}\label{marginals}
Uniformly over the integers $s,l,x$, with $s$ odd,
\begin{align*}
 \Pr(\sigma=s)&=\sqrt{2/(\pi c)}\;e^{-s^2/(2c)}+o(c^{-1/2}),\\
 \Pr(\lambda=l)&=\sqrt{3/(4\pi c)}\;e^{-3l^2/(4c)}+o(c^{-1/2}),\\
 \Pr(\xi=x)&=\sqrt{3/(2\pi c)}\;e^{-3x^2/(2c)}+o(c^{-1/2}).
\end{align*}
The signature is always odd. In particular $\Pr(\lambda=0)\sim\sqrt{3/(4\pi c)}$.
\end{corollary}

So one third of the asymptotic variance of the signature is already present without
orientations, and two thirds come from the linking number. Proposition~\ref{moments}
gives the variances themselves. The limit of $\sigma/\sqrt c$ is standard normal, as
Baker et al.\ \cite[Theorem~1.1]{baker} proved for knots. Among
two-bridge knots with $c$ crossings the proportion with signature zero is asymptotic to
$\sqrt{2/(\pi c)}$ by the count in
\cite[Remark~7.1 of the arXiv version]{sto}, with the same constant as in the first line of the
corollary.

Section~\ref{ideal} applies the theorem to the prediction of Cerf and Stasiak
\cite{cs} for the writhe of ideal links. That application was the starting
point. Reddmann \cite{redd} asked about a table of predictions without arrows,
indexed by the words in a binary tree of rational diagrams, and the average over
orientations explains his table.

\paragraph{Related work.} Stoimenow \cite{sto} leaves links aside and names their
orientation as one difficulty. Ray and Diao \cite{ray} enumerate oriented
rational links by genus and compute the average. Kogiso and Wakui
\cite[\S4]{kw} treat changes of orientation in rational diagrams, and Diao and Hetyei
\cite[\S10]{dh} use finite automata for the crossing signs and the number of components. Dion and Ray
\cite[Theorem~5.4]{dr} order the fractions of two-component two-bridge links by a height
and find the density of those whose linking number is not divisible by a given odd
prime. For random diagrams, instead of link types, limit laws for the linking number are known in
the petal model \cite{ehln}, where the limit is not normal, and for grid diagrams \cite{bk}.
Dunfield and Tiozzo \cite{dt} prove a central limit theorem for the signature of closures of
random positive $3$-braids.

The analytic method is standard, see Bender and Richmond \cite{br} and Flajolet and
Sedgewick \cite[Ch.~IX]{fs}. Up to a bounded term, the three statistics are additive along a walk with
six states (three positions of the marked end in Section~\ref{returns} times two relative
orientations), and local limit theorems for finite Markov chains go back to Kolmogorov, see the preface
of \cite{ds}. What is specific to links is the reduction to this walk and the resulting constants.
We have found no earlier joint local limit theorem for
these statistics on uniformly sampled two-component two-bridge link types of fixed crossing
number.

\sect{From links to words}\label{words}

Label four ports of a disc $a,b,c,d$ clockwise, starting at the upper
left. Begin with one crossing joining $a$ to $c$ over $b$ to $d$.
Read a word $w$ in $R,L$ from left to right. At each letter, extend
the indicated two ends outwards, exchanging their positions by one
crossing. Carry the other two ends straight to the enlarged boundary.
Finally put a crossing in the complementary disc of the sphere, joining
$a$ to $c$ under $b$ to $d$. Thus the empty word gives the Hopf diagram.

\begin{center}
\begin{minipage}{\textwidth}\centering
\setlength{\tabcolsep}{9pt}
\begin{tabular}{clcc}
\hline
Letter & Ends exchanged & Overpassing old end & New position of that end\\
\hline
$R$ & right pair $b,c$ & $b$ & $c$\\
$L$ & bottom pair $c,d$ & $d$ & $c$\\
\hline
\end{tabular}

\vspace{8pt}
\setlength{\unitlength}{1pt}
\newcommand{\sketch}{%
  \linethickness{1.1pt}
  \put(25,42){\line(1,-1){30}}
  \put(25,12){\line(1,1){12}}
  \put(43,30){\line(1,1){12}}}
\begin{tabular}{ccc}
\begin{picture}(80,54)
 \sketch
 \put(19,46){\makebox(0,0){$a$}}
 \put(61,46){\makebox(0,0){$b$}}
 \put(61,8){\makebox(0,0){$c$}}
 \put(19,8){\makebox(0,0){$d$}}
\end{picture}
&
\begin{picture}(80,54)
 \sketch
 \put(16,42){\makebox(0,0){$b$}}
 \put(64,42){\makebox(0,0){$b'$}}
 \put(64,12){\makebox(0,0){$c'$}}
 \put(16,12){\makebox(0,0){$c$}}
\end{picture}
&
\begin{picture}(80,54)
 \sketch
 \put(19,46){\makebox(0,0){$d$}}
 \put(61,46){\makebox(0,0){$c$}}
 \put(61,7){\makebox(0,0){$c'$}}
 \put(19,7){\makebox(0,0){$d'$}}
\end{picture}\\
\small Start & \small Right twist $R$ & \small Bottom twist $L$
\end{tabular}\\[3pt]
{\small\itshape Primes indicate ports on the enlarged boundary.}
\end{minipage}
\end{center}

At every stage the last crossings seen towards $a,c$ are overpasses
and those towards $b,d$ are underpasses. This proves alternation,
including the closing crossing. In an oriented diagram write $e_i=+1$ if the end
at port $i$ is directed out of the disc and $e_i=-1$ if it is directed inwards.
By the right-hand rule the first and last crossings each have sign $-e_a e_b$,
measured on the adjacent disc boundary. A right twist has sign $e_b e_c$ before
the exchange, and a bottom twist has sign $-e_c e_d$. Each exchange carries the
values $e_i$ with the ends. At closure opposite ports must have opposite values.
The word $R$ gives the right-handed trefoil, and exchanging $R$ and $L$ gives
the mirror image.

\begin{lemma}\label{faces}
The closed diagram is reduced. In its checkerboard colouring, let the regions on
the left and right of the first crossing be white. There are $W=2+\#R$ white and
$B=2+\#L$ black faces.
\end{lemma}
\begin{proof}
Trace the two colours of face boundaries separately. At the first crossing the
white arcs join $a,d$ and $b,c$, and the black arcs join $a,b$ and $c,d$. At a
right twist, white joins the old $b,c$ and pairs the new $b,c$. This closes one
white arc to a circle and replaces it by another arc. Black goes
straight through. At a bottom twist, black closes and replaces $cd$
and white goes straight through. Both boundary pairings therefore
persist. The outside crossing closes the two remaining arcs of
each colour separately. Since the projection is connected, the
boundary circuits trace the faces on the sphere.

At the first crossing the two arcs of each colour are distinct.
At a twist, the turning colour has separate old and new arcs, and
the straight colour runs along two distinct arcs. No later operation
joins distinct arcs of the same colour. This also holds at closure.
Thus no crossing has the same face in opposite sectors, as a nugatory
crossing would require.
\end{proof}

A word of length $n$ therefore gives a link with crossing number $n+2$, by the
theorem of Kauffman, Murasugi and Thistlethwaite on reduced alternating diagrams
\cite{kauffman}. The next statement controls the presentations of a link. Kogiso and Wakui
\cite[Theorem~3.2]{kw} treat the reversal of a word and the exchange of its letters in
their coding of rational links.

\begin{proposition}\label{reverse}
Every two-bridge knot or link with crossing number $n+2\ge2$ is the closure of a
word of length $n$. Two words give isotopic unoriented links exactly when they are
equal or each is the reverse of the other.
\end{proposition}
\begin{proof}
Start with $(u,v)=(1,1)$. Let $R$ replace $(u,v)$ by $(u+v,v)$ and let $L$
replace it by $(u,u+v)$. Then $u/v$ is Conway's fraction of the tangle in the
disc, with the sign for which the first crossing has fraction $1$, since a right twist
adds one to the fraction and a bottom twist adds one to its reciprocal. Both signs are in
use, see \cite{kl}. The other one replaces $q$ by $-q$ below, which does not affect the
statement. The outside crossing acts as one more right twist, followed by the
closure joining $a$ to $b$ and $c$ to $d$. So the closure of $w$ is the two-bridge
link $S(p,q)$ with $p=u+v$ and $q=v$ \cite{kl}. The Euclidean algorithm recovers
$w$ from $(u,v)$, so every pair of coprime integers $0<q<p$ occurs for exactly
one word. By Schubert's theorem \cite{schubert}, $S(p,q)$ and $S(p',q')$ are
isotopic as unoriented links exactly when $p=p'$ and $q'\equiv q^{\pm1}$ modulo $p$.

It remains to see that reversing the word inverts $q$. The letters act on
$(u,v)^{\mathsf T}$ by the matrices
\[
 A_R=\begin{pmatrix}1&1\\0&1\end{pmatrix},\qquad
 A_L=\begin{pmatrix}1&0\\1&1\end{pmatrix},\qquad
 A_i=JA_i^{\mathsf T}J,\quad J=\begin{pmatrix}0&1\\1&0\end{pmatrix}.
\]
If $w$ has the product $X=\left(\begin{smallmatrix}\alpha&\beta\\
\gamma&\delta\end{smallmatrix}\right)$, then its reverse has the product
$JX^{\mathsf T}J=\left(\begin{smallmatrix}\delta&\beta\\
\gamma&\alpha\end{smallmatrix}\right)$. Both give
$p=\alpha+\beta+\gamma+\delta$. The values of $q$ are $\gamma+\delta$ and
$\gamma+\alpha$, and since $\alpha\delta-\beta\gamma=1$,
\[
 (\gamma+\delta)(\gamma+\alpha)=\gamma p+1\equiv1\pmod p.\qedhere
\]
\end{proof}

Let $\W_n$ be the set of words of length $n$ whose closure has two components, and
let $D=\#R-\#L$.

\paragraph{Words and links.} Let $c\ge4$. By Proposition~\ref{reverse}, a link in $\Links_c$
comes from two words in $\W_{c-2}$, or from one if that word is a palindrome. There are at
most $2^{(c-1)/2}$ palindromes, and $|\W_{c-2}|$ is of order $2^c$ by
Proposition~\ref{gf}. So the link given by a uniform word in $\W_{c-2}$ has a law within
total variation distance $O(2^{-c/2})$ of the uniform law on $\Links_c$. The values of $M$
and $\xi$, and the law of $\lambda$ for a random relative orientation, depend only on the
link. The exact number of links in $\Links_c$ is due to Ernst and Sumners \cite{es}.

\begin{lemma}\label{signature}
For every word in $\W_n$ and either relative orientation, $2\xi=-(M+D)$.
\end{lemma}
\begin{proof}
Let $T=M+2\lambda$ be the writhe and $c=n+2$. For a reduced alternating diagram of a
non-split link, Traczyk's formula \cite[Theorem~2(2)]{traczyk} is $\sigma=s_A-c_+-1$, where $c_+$
is the number of positive crossings and $s_A$ the number of circles after every
crossing receives its $A$-smoothing. At the first crossing this smoothing merges
the left and right regions, which are white, and by alternation it merges the white
regions at every crossing. So the circles bound the black faces and $s_A=B$.
Since $c=W+B-2$ and $c_+=(c+T)/2$,
\[
  \sigma=\tfrac12(B-W-T)=-\tfrac12(D+M)-\lambda.
\]
Traczyk writes the formula with the numbers of regions, and his two colour names are
exchanged relative to ours.
\end{proof}

\sect{A decomposition at returns}\label{returns}

In the disc of the first crossing, mark the end at $c$, opposite $a$. Follow it
as the letters of a word are read. Since $a$ never moves, the diagram closes into two components exactly when
the marked end finishes at $c$. Indeed, otherwise the outside
connection joins the two original strands. The marked end follows
this diagram, with loops shown above the two outer states.
\[
 \overset{L\,\circlearrowleft}{b}
 \ \overset{R}{\longleftrightarrow}\ c\ \overset{L}{\longleftrightarrow}\
 \overset{R\,\circlearrowleft}{d}
\]
Whenever the marked end is at $c$, let $s=e_ae_b$. This is the relative
orientation of the two strands, as seen from the current disc.

\begin{lemma}\label{block}
Each word in $\W_n$ is a unique concatenation of the blocks below, with $m\ge0$.
Their contributions to $M$, $D$ and $\xi$ add.
\[
\begin{array}{c|rrr}
  \text{block} & M&D&\xi\\\hline
  R L^m R & m & 2-m & -1\\
  L R^m L & -m & m-2 & 1
\end{array}
\]
A block with $m$ even contributes $-s$ to $\lambda$ and preserves $s$. A block
with $m$ odd contributes nothing to $\lambda$ and reverses $s$. If $s$ has the
values $s_0$ before the first block and $s_1$ after the last, then the first and
last crossings of the diagram contribute $-(s_0+s_1)/2$ to $\lambda$.
\end{lemma}
\begin{proof}
Cut at every return to $c$. After an $R$, the mark at $b$ waits for
the next $R$ while any number of $L$'s exchange the two ends of the
other strand. Those ends carry opposite values, so every intervening
$L$ has sign $+1$ and contributes to $M$. Similarly, after an $L$, each intervening
$R$ has sign $-1$. All steps moving the mark are mixed crossings,
as are the first and last crossings of the closed diagram. This gives $M$ and $D$,
and Lemma~\ref{signature} gives $\xi$.

For $\lambda$ we may take $e_a=1$. At the start of a block, $e_c=-1$, $e_b=s$ and
$e_d=-s$. In $RL^mR$ the first $R$ has sign $-s$ and moves the value $s$ to port $c$.
After $m$ exchanges with port $d$ the value at $c$ is $(-1)^ms$. The last $R$ has
sign $-(-1)^ms$ and returns the value $(-1)^ms$ to $b$. In $LR^mL$ the first $L$ has sign
$-s$ and moves the value $-s$ to $c$, which becomes $-(-1)^ms$ after $m$ exchanges
with $b$. The last $L$ again has sign $-(-1)^ms$, and the value left at $b$ is
$(-1)^ms$. Halve the sum of the two signs. The first and last crossings have signs
$-s_0$ and $-s_1$.
\end{proof}

Thus $-\xi$ is simply the number of blocks beginning with $R$ minus the number
beginning with $L$. If there are $N$ blocks, of which $N_1$ have $m$ odd, then
$s_1=(-1)^{N_1}s_0$, so $\lambda\equiv N-N_1+1$ if $N_1$ is even and
$\lambda\equiv N-N_1$ if $N_1$ is odd. In both cases
\begin{equation}\label{parity}
  \lambda\equiv\xi+1,\qquad M\equiv n\pmod2,
\end{equation}
where the second congruence holds because $M+2\lambda$ is a sum of $n+2$ signs.

\sect{Enumeration and second moments}

For $\theta=(\mu,\beta,\gamma)\in\mathbb R^3$ collect the blocks with $m$ even and
with $m$ odd in
\[
 E=2\sum_{m\text{ even}}z^{m+2}\cos(m\mu-\beta),\qquad
 O=2\sum_{m\text{ odd}}z^{m+2}\cos(m\mu-\beta).
\]

\begin{proposition}\label{gf}
Summing over the words in $\W_n$ and both relative orientations,
\begin{equation}\label{Phi}
 \Phi(z,\theta)=\sum_{n\ge0}z^n\sum_{w\in\W_n}\sum_{s_0=\pm1}
   e^{i(\mu M+\beta\xi+\gamma\lambda)}
 =\frac{2\cos\gamma-2E+2O}{1-2E\cos\gamma+E^2-O^2}.
\end{equation}
In particular
\[
 \sum_{n\ge0}|\W_n|z^n=\frac{1-z}{(1-2z)(1+z)},\qquad |\W_n|=\frac{2^n+2(-1)^n}{3}.
\]
\end{proposition}
\begin{proof}
By Lemma~\ref{block} the blocks act on the two values of $s$ through the matrix
\[
 T=\begin{pmatrix}e^{-i\gamma}E&O\\O&e^{i\gamma}E\end{pmatrix},
\]
and the end crossings contribute the vector $u=(e^{-i\gamma/2},e^{i\gamma/2})$ on
both sides. By unique concatenation $\Phi=u(1-T)^{-1}u^{\mathsf T}$, which is
\eqref{Phi}. At $\theta=0$ we have
$E+O=2z^2/(1-z)$ and $\Phi=2/(1-E-O)$.
\end{proof}

At $\theta=0$ the denominator in \eqref{Phi} is simply $1-4z^2$, since
\begin{equation}\label{denominator}
 1-E-O=\frac{(1-2z)(1+z)}{1-z},\qquad 1-E+O=\frac{(1+2z)(1-z)}{1+z}.
\end{equation}

\begin{proposition}\label{moments}
Choose $w\in\W_n$ uniformly, $n\ge2$, and one of the two relative orientations. All
the statistics have mean zero. Up to an error $O(n2^{-n})$,
\begin{align*}
 \Var(M)&=n-\tfrac83,&\Var(\lambda)&=\tfrac23n+\tfrac{29}{18}+\tfrac92(-1)^n,\\
 \Var(\xi)&=\tfrac13n+\tfrac29,&\Var(\sigma)&=n+\tfrac{11}6+\tfrac92(-1)^n.
\end{align*}
For a uniform link in $\Links_c$, $c\ge4$, and a uniform relative orientation the means are
again zero, and the same formulas hold with $n=c-2$ up to an error $O(c^22^{-c/2})$.
\end{proposition}
\begin{proof}
Exchanging $R$ and $L$ negates $M$ and $\xi$. Reversing one component negates
$\lambda$ and fixes $M$ and $\xi$, so $\lambda$ has mean zero and is uncorrelated
with both. Differentiate \eqref{Phi} twice at $\theta=0$. For example, with
\eqref{denominator},
\begin{align*}
 \sum_nz^n\sum_{w,s_0}\lambda^2&=\frac{2}{1-4z^2}
   +\frac{8z^2}{(1+z)^2(1-2z)^2(1+2z)},\\
 \sum_nz^n\sum_{w,s_0}\xi^2&=\frac{4z^2(1-z)}{(1+z)^2(1-2z)^2}.
\end{align*}
Expand in partial fractions and divide by $2|\W_n|$. The poles at $z=1/2$ give the
linear terms and the constants. The pole at $z=-1/2$ gives the term $\frac92(-1)^n$,
and the poles at $\pm1$ and the term $2(-1)^n$ in $|\W_n|$ give the error. The calculation for $M$ is the same,
and $\Var(\sigma)=\Var(\xi)+\Var(\lambda)$.

For links the means vanish by the same two symmetries, since $\Links_c$ is closed under
mirror images. All four statistics are at most $2c$ in absolute value. The laws of a
uniform link and of the link of a uniform word differ by $O(2^{-c/2})$ in total variation,
so the second moments differ by $O(c^22^{-c/2})$.
\end{proof}

\sect{Proof of the local limit theorem}

Let $X=(M,\xi,\lambda)$ for a uniform word in $\W_n$ and a uniform relative
orientation, and let $\varphi_n(\theta)=\E e^{i\theta\cdot X}$. Then
$2|\W_n|\varphi_n(\theta)=[z^n]\Phi(z,\theta)$. Write $\Delta(z,\theta)$ for the
denominator in \eqref{Phi} and
\[
 Q(\theta)=\mu^2-\tfrac23\mu\beta+\tfrac13\beta^2+\tfrac23\gamma^2 .
\]
By \eqref{parity}, the characteristic function satisfies
$|\varphi_n(\theta+\kappa)|=|\varphi_n(\theta)|$ for the four points
\[
 \Gamma=\{(\mu,\beta,\gamma):\mu\in\{0,\pi\},\ \beta=\gamma\in\{0,\pi\}\}.
\]

\begin{lemma}\label{estimates}
There are $\delta,C,k_0>0$ and $0<\eta<1$ such that for all $n\ge2$
\begin{align}
 |\varphi_n(\theta)|&\le Ce^{-k_0n|\theta|^2}+C\eta^n&&\text{if }|\theta|\le\delta,\label{near}\\
 |\varphi_n(\theta)|&\le C\eta^n&&\text{if }\theta\text{ has distance at least }
   \delta\text{ from }\Gamma+2\pi\Z^3.\label{far}
\end{align}
For fixed $\theta$, moreover, $\varphi_n(\theta/\sqrt n)\to e^{-Q(\theta)/2}$.
\end{lemma}
\begin{proof}
\emph{Near zero.} On $|z|\le3/4$ the function $\Delta$ is analytic in $z$ and
$\theta$. It is even in $z$, because $E$ is even and $O$ is odd. At $\theta=0$ it is
$1-4z^2$. By Rouch\'e's theorem and the implicit function theorem, for small
$\theta$ it has exactly the two zeros $\pm\rho(\theta)$ in this disc, both simple, with
$\rho$ analytic and $\rho(0)=1/2$. For real $\theta$ the function is real on the real
axis, so $\rho$ is real. Subtract the two principal parts and
use Cauchy's estimate on $|z|=3/4$. With analytic amplitudes $A_\pm$,
\begin{equation}\label{poles}
 [z^n]\Phi(z,\theta)=\bigl(A_+(\theta)+(-1)^nA_-(\theta)\bigr)\rho(\theta)^{-n}
   +O\bigl((4/3)^n\bigr).
\end{equation}
The numerator in \eqref{Phi} is $2(1-E+O)$ at $\theta=0$, and it vanishes at
$z=-1/2$ by \eqref{denominator}. So $A_-(0)=0$, and $A_+(0)=2/3$ since
$2|\W_n|\sim\frac23 2^n$.

To expand $\rho$, note that $E=2/3$ and $O=1/3$ at $z=1/2$, $\theta=0$. At
$z=1/2$ the partial derivatives of $\Delta$ in $E$ and in $O$ are therefore both $-2/3$.
To second order in $\theta$ this gives
\[
 \Delta(\tfrac12,\theta)
 =\tfrac23\gamma^2+\tfrac23\cdot\tfrac12\sum_{m\ge0}2^{-m-1}(m\mu-\beta)^2
 =\tfrac23\gamma^2+\tfrac13(3\mu^2-2\mu\beta+\beta^2)=Q(\theta),
\]
since a geometric variable with the weights $2^{-m-1}$ has first and second moments
$1$ and $3$.
Hence $4\rho^2=1+Q(\theta)+O(|\theta|^3)$ and
$2\rho(\theta)=\exp\{\frac12Q(\theta)+O(|\theta|^3)\}$. The form $Q$ is positive
definite. Divide \eqref{poles} by $2|\W_n|$. This gives \eqref{near} and the pointwise limit.

\emph{Away from $\Gamma$.} Suppose that $\Delta(z,\theta)=0$ with $|z|\le1/2$. Then the
matrix $T$ in the proof of Proposition~\ref{gf} has an eigenvector $f=(f_+,f_-)$ with
eigenvalue $1$. Each row of $T$ is a sum over blocks. A block with parameter $m$ and
sign $\varepsilon=\pm1$ has weight of modulus $|z|^{m+2}\le2^{-m-2}$, and these bounds sum to
one. Looking at a row where $|f_s|$ is largest, we must have equality throughout:
$z=\frac12e^{i\alpha}$, $|f_+|=|f_-|$, and every term in the row has the argument of $f_s$.
The same then holds in the other row. So for $\varepsilon,s\in\{-1,1\}$, modulo $2\pi$,
\begin{align*}
 (m+2)\alpha+\varepsilon(m\mu-\beta)-s\gamma&\equiv0&&(m\text{ even}),\\
 (m+2)\alpha+\varepsilon(m\mu-\beta)&\equiv\arg(f_s/f_{-s})&&(m\text{ odd}).
\end{align*}
The case $m=0$ gives $2\beta\equiv2\gamma\equiv0$ and $2\alpha\equiv\beta+\gamma$.
The case $m=1$, compared for $\varepsilon=\pm1$, gives $2(\mu-\beta)\equiv0$, so
$2\mu\equiv0$. Subtracting the case $m=0$ from $m=2$ gives
$2\alpha\equiv-2\varepsilon\mu\equiv0$. Hence $\beta\equiv\gamma$ and
$\theta\in\Gamma+2\pi\Z^3$.

On the compact set of $\theta\in[-\pi,\pi]^3$ at distance at least $\delta$ from
$\Gamma+2\pi\Z^3$, there is therefore a common radius $r>1/2$ such that $\Delta$ has no
zero with $|z|\le r$. Cauchy's estimate gives $\varphi_n(\theta)=O((2r)^{-n})$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{joint}]
First consider the random word. The congruences are \eqref{parity}. Let $k=(m,x,l)$
satisfy them. By Fourier inversion
\[
 \Pr(X=k)=\frac1{(2\pi)^3}\int_{(-\pi,\pi]^3}e^{-i\theta\cdot k}\varphi_n(\theta)\,d\theta.
\]
The integrand is $2\pi$-periodic, so this is an integral over the torus
$\mathbb R^3/2\pi\Z^3$. We may take $\delta<1$, so that the balls of radius $\delta$ around the
four points of $\Gamma$ are disjoint in the torus. Outside them the integral is exponentially
small by \eqref{far}. For $\kappa\in\Gamma$ the vectors $X$ and
$k$ satisfy the same congruences, so $e^{i\kappa\cdot(X-k)}=1$ and the four balls
contribute equally. Put $\theta=u/\sqrt n$ in the ball around zero. By \eqref{near},
$|\varphi_n(u/\sqrt n)|\le Ce^{-k_0|u|^2}+C\eta^n$ for $|u|\le\delta\sqrt n$. The last term
contributes $O(n^{3/2}\eta^n)$ to the integral over this ball. So by dominated convergence
\[
 \int_{|u|\le\delta\sqrt n}\bigl|\varphi_n(u/\sqrt n)-e^{-Q(u)/2}\bigr|\,du\longrightarrow0.
\]
The factor $e^{-iu\cdot k/\sqrt n}$ has modulus one, so this bound holds for all $k$ at once.
Therefore, uniformly in $k$,
\[
 n^{3/2}\Pr(X=k)=\frac4{(2\pi)^3}\int_{\mathbb R^3}e^{-iu\cdot k/\sqrt n}e^{-Q(u)/2}\,du+o(1).
\]
The matrix of $Q$ has determinant $\frac29\cdot\frac23=\frac4{27}$, and the quadratic form
of the inverse matrix is $3x^2+\frac32l^2+\frac32(m+x)^2$. The Gaussian integral is therefore the
main term in the theorem with $n$ in place of $c=n+2$. The replacement changes it by
$O(n^{-5/2})$, uniformly.

Passing from words to links changes every probability by $O(2^{-c/2})$, as shown in
Section~\ref{words}. This proves the local estimate, and the
convergence in law follows from the pointwise limit in Lemma~\ref{estimates}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{marginals}]
Let $Y=v\cdot X$ for a nonzero integer vector $v$. Its characteristic function is
$\varphi_n(tv)$. The same inversion applies on $(-\pi,\pi]$, with one main contribution from each
point $t$ with $tv\in\Gamma+2\pi\Z^3$. For $\xi$ and $\lambda$ there is only $t=0$. For
$\sigma=\xi-\lambda$ these are $t=0,\pi$. By \eqref{parity} $\sigma$ is odd, so
$e^{i\pi(\sigma-s)}=1$ for every odd $s$, attained or not, and the two contributions are equal.
The variances per crossing are $Q(v)$, namely $1$ for $\sigma$, $\frac13$ for $\xi$ and $\frac23$
for $\lambda$. The passage from words
to links is unchanged.
\end{proof}

If links are identified with their mirror images, the asymptotic probabilities of
$\lambda=0$ and $S=0$ below are the same. An achiral link corresponds to a word that is
invariant under reversal combined with the exchange of $R$ and $L$, and there are at
most $2^{n/2}$ of these.

\sect{The predicted writhe of ideal links}\label{ideal}

Cerf and Stasiak \cite{cs} predict the average writhe of an ideal, that is
ropelength-minimizing, configuration of an oriented alternating link $L$ from a reduced
alternating diagram. In the checkerboard form attributed there to D.~Thurston,
the prediction is $w+\frac37(W-B)$, where $w$ is the writhe of the diagram and
$W-B=1$ for the right-handed trefoil. No claim about actual ideal configurations is made
here. In our diagrams $w=M+2\lambda$, and $W-B=D$ by Lemma~\ref{faces}. With
Lemma~\ref{signature}, in units of one seventh,
\[
 7\PWr=7w+3D=4w-6\sigma .
\]
The second form also follows for every oriented non-split alternating link from the
nullification formula in \cite{cs} and Hongler's theorem \cite{hongler} that the nullification
writhe is $-\sigma$. Averaging over orientations gives
\begin{equation}\label{S}
 S=7M+3D=4M-6\xi,\qquad {7\PWr}-S=14\lambda .
\end{equation}
Reddmann \cite{redd} found the expression $7M+3D$ from examples. For instance
$LRL$ has $M=D=-1$ and $S=-10$. At the Hopf link $S=0$, while the two
oriented predictions are $\pm14$ in these units, so his values need the
average over orientations. For $R^{N-2}$ with $N$ even, the oriented
values are $10N-6$ and $-4N-6$, in agreement with \cite[eqs.~(4)--(5)]{conway}, and
their mean is $3(N-2)$.

\begin{theorem}\label{cancel}
For a uniform word in $\W_n$ with $n\ge2$,
\begin{equation}\label{variance}
 \Var(S)=44n-56+\frac{48+(120-72n)(-1)^n}{2^n+2(-1)^n}.
\end{equation}
For a uniform link in $\Links_c$ with $c\ge4$ we have $\Var(S)=44c-144+O(c^22^{-c/2})$, and
as $c\to\infty$, uniformly for $j\in\Z$,
\[
 \Pr(S=2j)=\frac{1}{\sqrt{22\pi c}}\exp\!\left(-\frac{j^2}{22c}\right)+o(c^{-1/2}).
\]
In particular $\Pr(S=0)\sim(22\pi c)^{-1/2}$.
\end{theorem}
\begin{proof}
By \eqref{S} and Lemma~\ref{block} the blocks $RL^mR$ and $LR^mL$ contribute
$6+4m$ and $-(6+4m)$ to $S$. Let $G(z,t)=\sum_nz^n\sum_{w\in\W_n}e^{tS}$. The first
derivative of the block sum vanishes at $t=0$, so
\[
 G_{tt}(z,0)=G(z,0)^2\sum_{m\ge0}2(6+4m)^2z^{m+2}
 =\frac{8z^2(9-2z+z^2)}{(1-z)(1-2z)^2(1+z)^2}.
\]
Partial fractions give
$3[z^n]G_{tt}(z,0)=(44n-56)2^n+(16n+8)(-1)^n+48$.
Dividing by $3|\W_n|$ proves~\eqref{variance}. For links put $n=c-2$. The change of
law has total variation $O(2^{-c/2})$, and $S^2=O(c^2)$.

For the local statement apply the proof of Corollary~\ref{marginals} to
$S/2=2M-3\xi$, with $v=(2,-3,0)$. If $tv\in\Gamma+2\pi\Z^3$, then the last coordinate gives
$3t\equiv0$ modulo $2\pi$, and the first gives $4t\equiv0$. So $t\equiv0$ is the only such
point. The variance per crossing is $Q(2,-3,0)=4+4+3=11$.
\end{proof}

Each block contributes an odd integer to $S/2$, so exact cancellation requires an even
number of blocks. The length may still be odd. For example
$(RL^3R)(LL)(LL)(LL)$ has $M=3$, $D=-7$ and $S=0$. For the prediction itself, with a random
relative orientation, ${7\PWr}/2=2M-3\xi+7\lambda$ has variance $\frac{131}{3}$ per crossing,
so $\PWr$ is asymptotically normal with variance $\frac{524}{147}c$.

\sect{Checks and provenance}
Computer checks compared the word rules with facts that do not use our diagrams.
For all $2{,}731$ two-component words of length at most $12$, Lemma~\ref{block} gives a
signature and a linking number for each of the two relative orientations. These two pairs
are the values of the classical sums of Shinohara \cite[Theorem~2]{shinohara} and
Tuler \cite{tuler} at $(p,q)$ and $(p,q-p)$, in one order or the other. The signs of the sums
are fixed so that the positive Hopf link has $\sigma=-1$ and $\lambda=1$. Reversal acts as stated in
Proposition~\ref{reverse}, and the coefficients of \eqref{Phi} equal the direct counts. For all
$131{,}071$ words of length at most $16$, a separate program traces the faces of the drawings in
Section~\ref{words} and computes the signs from tangent vectors. The variance \eqref{variance}
was verified in integers for $2\le n\le800$.

The table lists probabilities for uniform words of length $c-2$, rounded from exact counts,
and their quotients by the leading terms $\sqrt{3/(4\pi c)}$, $\sqrt{2/(\pi c)}$ and
$1/\sqrt{22\pi c}$.
\begin{center}
\setlength{\tabcolsep}{9pt}
\begin{tabular}{r|cc|cc|cc}
$c$ & $\Pr(\lambda=0)$ & quotient & $\Pr(\sigma=1)$ & quotient & $\Pr(S=0)$ & quotient\\\hline
 50 & 0.06251 & 0.905 & 0.10603 & 0.940 & 0.01748 & 1.027\\
 51 & 0.07143 & 1.044 & 0.11540 & 1.033 & 0.01672 & 0.993\\
100 & 0.04656 & 0.953 & 0.07742 & 0.970 & 0.01209 & 1.005\\
101 & 0.04966 & 1.021 & 0.08067 & 1.016 & 0.01202 & 1.005\\
400 & 0.02415 & 0.988 & 0.03960 & 0.993 & 0.00602 & 1.001\\
401 & 0.02453 & 1.005 & 0.04000 & 1.004 & 0.00601 & 1.001
\end{tabular}
\end{center}
The alternation between even and odd $c$ for $\lambda$ and $\sigma$ reflects the term
$\frac92(-1)^n$ in Proposition~\ref{moments}, which comes from the second pole in \eqref{poles}.
For $S$ we have $\gamma=0$, the factor $1-E+O$ cancels in \eqref{Phi}, and this pole is absent.

\paragraph{Provenance.}
Reddmann proposed the word identity in \eqref{S} and supplied examples \cite{redd}.
Left to Solve
\href{https://github.com/lefttosolve2/open-math-agents/pull/327288}{\#327288}
by \texttt{mk1over137-source} contains a
\href{https://github.com/mk1over137-source/open-math-agents/blob/3a3ded0cefce726ad839bf08ffcd53c6c8d06479/statements/mo-509245.lean}{Lean model}
of the crossings and smoothing counts and a
\href{https://github.com/mk1over137-source/open-math-agents/blob/3a3ded0cefce726ad839bf08ffcd53c6c8d06479/proofs/mo-509245.lean}{proof}
of $S=7M+3D$ and of the orientation correction in that model.

A separate development in Lean~4 with Mathlib proves Theorems~\ref{joint} and~\ref{cancel},
Corollary~\ref{marginals}, the second moments, a local limit theorem for $\PWr$ and the combinatorial
statements behind them. It follows the ends, signs and smoothings of Section~\ref{words}. A link is
there a word up to Schubert's condition on $(p,q)$, and the signature is defined by Traczyk's
expression. The theorems of Schubert, of Kauffman, Murasugi and Thistlethwaite and of Traczyk, the
flype theorem, the identification of a closed word with $S(p,q)$, the reading of the drawings and the
fact that the diagrams are alternating and reduced remain outside Lean. In place
of Lemma~\ref{estimates} it uses a direct estimate for the walk of the marked end and its
orientation. The Lean files and the check programs are archived at \cite{archive}.

OpenAI Codex wrote a first version of the paper, which proved the results of
Section~\ref{ideal} for words, and numerical feedback on it suggested the constant $-56$.
Claude Opus 5.6 (Anthropic) derived and wrote the passage to links, the results on the
linking number and the signature, and the separate Lean development. The programs were written
by the same systems. No specialist has read the proofs.

\begingroup
\small\linespread{1}\selectfont

\endgroup
\end{document}